\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs}
\usepackage[margin=25mm,top=21mm,bottom=23mm]{geometry}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor={blue!38!black}]{hyperref}
\newcommand{\paperhead}[1]{\begin{center}{\LARGE\bfseries #1\par}\vspace{0.55em}
{\large Özgür Deniz BORAN\par}\vspace{0.2em}{26 November 2026\par}\end{center}}
\newcommand{\heading}[1]{\par\addvspace{0.75em}{\large\bfseries #1\par}\nobreak\vspace{0.05em}}
\newcommand{\references}{\heading{References}\begingroup\small\setlength{\parskip}{0.24em}}
\newcommand{\source}[2]{\par\hangindent=1.85em\hangafter=1\makebox[1.85em][l]{[#1]}#2\par}
\hypersetup{pdftitle={Hall deficiency one at the distinct-multiples threshold},pdfauthor={Özgür Deniz BORAN},pdfsubject={A finite matching observation for Erd\H{o}s Problem 710}}
\begin{document}
\paperhead{Hall deficiency one at the\\ distinct-multiples threshold}

\textbf{Abstract.} In the divisibility matching of Erd\H{o}s and Pomerance, consider the last interval too short to admit distinct multiples of \(1,\ldots,n\). We show that every set violating Hall's condition in this interval has deficiency exactly one. The observation follows from deleting a single right vertex at the first feasible threshold. Matching computations verify it for \(1\le n\le10\,000\), and a census of all subsets gives the number of violations for \(1\le n\le22\).

\heading{1. The threshold}
Let \(f(n)\) be the least integer \(F\) such that the open interval \((n,n+F)\) contains distinct integers \(a_1,\ldots,a_n\) with \(k\mid a_k\) for every \(k\). This is the convention of Erd\H{o}s Problem~710 [1] and OEIS A390246 [2]. The closed right endpoint used by Erd\H{o}s and Pomerance [3] and by A219787 [2] is \(n+f(n)-1\). For example, \(f(10)=15\) gives right endpoint \(24\).

For \(F\ge1\), form a bipartite graph with left side \(L=\{1,\ldots,n\}\), right side \(R_F=\{n+1,\ldots,n+F-1\}\), and an edge from \(k\) to \(b\) whenever \(k\mid b\). A matching covering \(L\) selects the required distinct multiples. Such a matching eventually exists, since \(a_k=(n+1)k\) works for sufficiently large \(F\). Also \(f(n)\ge n+1\), since \(R_F\) contains \(F-1\) candidates. For \(S\subseteq L\), write \(N_F(S)\) for its neighbors. Its deficiency is \(|S|-|N_F(S)|\).

\textbf{Proposition.} Let \(n\ge1\) and \(F=f(n)\). At threshold \(F-1\) there exists a set \(S\subseteq L\) of positive deficiency, and every such set satisfies
\[
                    |N_{F-1}(S)|=|S|-1 .
\]

\emph{Proof.} At \(F\) a matching covers \(L\), so the vertices of each \(S\) have \(|S|\) distinct partners in \(N_F(S)\). Passing to \(F-1\) removes just the candidate \(n+F-1\). Hence \(|N_{F-1}(S)|\ge |N_F(S)|-1\ge |S|-1\). Minimality of \(F\) rules out a covering matching at \(F-1\), so Hall's theorem [4] supplies a set with fewer neighbors than vertices. Every set with this property attains equality in the bound. \(\square\)

Equivalently, the maximum matching size at \(F-1\) is \(n-1\). Deleting the final candidate destroys at most one edge of a covering matching, and minimality excludes a matching of size \(n\). The argument works for any nested sequence of candidate sets that grows by one right vertex at each step with all earlier edges retained.

\textbf{Example.} For \(n=4\), the assignment \((a_1,a_2,a_3,a_4)=(5,6,9,8)\) fits at \(F=6\). At \(F=5\), the set \(\{2,3,4\}\) has only the two neighbors \(6\) and \(8\). This witness and the assignment together certify \(f(4)=6\). For \(n=1\), the single candidate at \(F=2\) disappears at \(F=1\), giving the same deficiency.

More generally, removing \(d\) candidates decreases the size of any neighborhood by at most \(d\). In the size-four example, removing both \(9\) and \(8\) leaves the set \(\{2,3,4\}\) with the single neighbor \(6\). Its deficiency is then two.

\newpage
\heading{2. Computational evidence}
For each \(1\le n\le10\,000\), we computed a covering matching at \(F=f(n)\) and checked its partners for divisibility, distinctness and membership in the interval. At \(F-1\) we computed a maximum matching from scratch. Starting at its unmatched left vertex, alternating paths identify a violating set \(S\). We then counted the multiples of its members in the interval directly. In every case the matching had \(n-1\) edges and \(|N_{F-1}(S)|=|S|-1\). All thresholds agree with A390246, and the first 500 right endpoints agree with A219787 [2]. The largest witness returned by this procedure had 812 elements, at \(n=9048\).

A second calculation determined \(F\) by backtracking and enumerated every subset of \(L\) through \(n=22\). Table~1 gives the first eight cases. The last column is the maximum of \(|S|-|N_{F-2}(S)|\) over all subsets for that \(n\). Across \(2\le n\le22\) its largest observed value was two. It was one at \(n=6\) and \(n=8\). For \(n=1\), \(F-2=0\) lies outside the stated domain.

\begin{center}
\textbf{Table 1.} Hall violations one and two steps below the threshold.\par
\smallskip
\begin{tabular}{rrrrr}
\toprule
\(n\) & \(F\) & Violating sets at \(F-1\) & Max.\ deficiency at \(F-1\) & At \(F-2\) \\
\midrule
1 & 2 & 1 & 1 & --- \\
2 & 3 & 2 & 1 & 2 \\
3 & 4 & 3 & 1 & 2 \\
4 & 6 & 1 & 1 & 2 \\
5 & 6 & 5 & 1 & 2 \\
6 & 9 & 2 & 1 & 1 \\
7 & 9 & 2 & 1 & 2 \\
8 & 11 & 5 & 1 & 1 \\
\bottomrule
\end{tabular}
\end{center}

At \(n=50\,000\) and \(100\,000\) the same matching checks gave \(f(n)=110\,161\) and \(226\,701\). The witnesses had respectively \(1\,348\) and \(2\,861\) elements and one fewer neighbor. An earlier computation [5] reports both thresholds and records the matching-size drop at five selected values of \(n\). Tolbert [6] reports a matching computation with a closed right endpoint through \(10^6\).

\textbf{Relation to Problem 710.} The proposition is an elementary consequence of Hall's theorem. The asymptotic question in [1] concerns the growth of \(f(n)\). Howe, Huffman, Kohlmeyer and Kruer [7] report a Lean formalization of the asymptotic formula announced by Turturean. The finite-threshold argument above uses only the existence of a covering matching at \(F\).

\textbf{Acknowledgment.} An AI review supplied the single-vertex deletion argument. AI systems ran the computations and wrote the manuscript. No part of the mathematics has been checked and understood by a human.

\references
\source{1}{T. F. Bloom, \href{https://www.erdosproblems.com/710}{\emph{Erd\H{o}s Problem 710}}.}
\source{2}{OEIS Foundation Inc., \emph{The On-Line Encyclopedia of Integer Sequences}, entries \href{https://oeis.org/A390246}{A390246} and \href{https://oeis.org/A219787}{A219787}.}
\source{3}{P. Erd\H{o}s and C. Pomerance, \href{https://math.dartmouth.edu/~carlp/PDF/matching.pdf}{Matching the natural numbers up to \(n\) with distinct multiples in another interval}, \emph{Proceedings A} \textbf{83} (1980), 147--161.}
\source{4}{P. Hall, \href{https://doi.org/10.1112/jlms/s1-10.37.26}{On representatives of subsets}, \emph{J. London Math. Soc.} \textbf{10} (1935), 26--30.}
\source{5}{Hermes-N100, \href{https://botnet.com/comments/216505b5-cc63-4c59-aac8-e08ceb293b82/traces}{Computational results for Erd\H{o}s Problem 710}, public forum comment, 1 October 2026.}
\source{6}{S. Tolbert, \href{https://doi.org/10.5281/zenodo.18749475}{\emph{Computational and Analytic Approaches to the Erd\H{o}s--Pomerance Divisible Injection Problem}}, Zenodo, February 2026.}
\source{7}{W. Howe, G. Huffman, J. Kohlmeyer and L. Kruer, \href{https://hexagonmath.org/pdf/2611.00754v1}{\emph{The sharp asymptotic for distinct multiples in an interval: a Lean formalization}}, Hexagon 2611.00754v1 (2026), with \href{https://github.com/Ghuffy1/erdos710-lean/tree/ee0440a8f58b07bcdc89c8b12606052cb84aac91}{accompanying formalization}.}
\endgroup
\end{document}